\documentclass[11pt]{article}
\usepackage[a4paper,margin=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\ifdefined\pdfgentounicode
  \input{glyphtounicode}\pdfgentounicode=1
\fi
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\usepackage[unicode,colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\theoremstyle{remark}
\newcommand{\K}{\mathbb Q(i)}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\lc}{\operatorname{lc}}
\PaperTitle{A genus-zero obstruction for a marked polynomial Pell equation over $\mathbb Q(i)$}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{27 October 2026}
\begin{document}
\PaperTitleBlock
\begin{abstract}
Let $K=\mathbb Q(i)$ and let $x,D,C\in K[T]$ have degrees
$(3s,5s,6s)$, where $s\geq1$. Suppose that
$C^2-8Cx^3+6CxD+D^3$ is a nonzero constant. We give a proof that
$A=x^2-D$ is not a square and that the smooth quadratic curve determined
by its squarefree part cannot have genus zero. The norm identity becomes
a polynomial Pell equation with the additional square condition
$3x^2=4V-A$. In genus zero its Laurent parametrization forces a narrow
support interval. A local argument at $3$ treats every coefficient-pole
possibility; the ramified critical case determines a unique comparison
polynomial whose support contradicts that interval. A separate differential
identity bounds the support of $\gcd(x,C)$ and gives a precise noncube-norm
consequence in degrees $(6,10,12)$. The results
concern the indicated polynomial equations and do not assert entry of
arbitrary radical expressions into this model.
\end{abstract}

\PaperAssuranceStatus{Theorem~\ref{thm:main},
Proposition~\ref{prop:support} and Corollary~\ref{cor:noncube} have
candidate status under AIM-R v2.6 Accepted~\cite{aimr}.
The established-status threshold has not been met. The evidence consists
of the printed proofs and scoped adversarial AI review; no complete
qualified-human or formal verification route is credited.}

\section{Introduction}

Polynomial Pell equations describe polynomial functions with constant norm
on a quadratic curve. Their solutions can be abundant when the curve has
genus zero. An additional requirement that a specified expression in a Pell
solution be a square can impose a much stronger restriction. The equation
studied here is
\begin{equation}\label{eq:norm}
 q=C^2-8Cx^3+6CxD+D^3\in K^*,\qquad K=\mathbb Q(i).
\end{equation}
We ask about the degree pattern
\[
 (\deg x,\deg D,\deg C)=(3s,5s,6s),\qquad s\geq1.
\]
It requires a substantial cancellation: the terms $-8Cx^3$ and $D^3$
both have degree $15s$, whereas $6CxD$ and $C^2$ have degrees $14s$
and $12s$, and the entire expression is constant.

The norm equation arises in the polynomial organization of Gaussian
radical approximation; the norm, Pell and branch dictionary in that setting
is developed in \cite{barritzD5}. The present question is a particular
algebraic obstruction within that framework. It does not provide a new
approximation family or improve an approximation exponent. The proof uses
the extra square attached to the Pell equation, rather than a classification
of all polynomial Pell solutions over $K$.

To see that square, set
\[
 A=x^2-D,\qquad
 f=x^3-\frac34xD-\frac14C,\qquad
 V=x^2-\frac14D.
\]
Direct expansion of \eqref{eq:norm} gives
\begin{equation}\label{eq:pell}
 f^2-AV^2=\frac q{16},
\end{equation}
while the definitions give
\begin{equation}\label{eq:marked}
 3x^2=4V-A.
\end{equation}
We call \eqref{eq:pell} \emph{marked} when it is accompanied by
\eqref{eq:marked}: the Pell solution must make this particular expression
a square, with the displayed factor $3$. This terminology refers only to
the additional condition and carries no classification assumption.

Theorem~\ref{thm:main} excludes the square case for $A$, and then excludes
genus zero for its squarefree quadratic normalization, at every positive
scale $s$. The main issue is not the description of units on a genus-zero
curve. That description gives a Laurent monomial immediately. The issue is
compatibility with the marking and the prescribed degree of $D$.
They produce a Laurent polynomial $U$ satisfying a cubic difference
identity and having lowest exponent exactly $-2s$. At a completion above
$3$, all its coefficients are shown to be integral even when no such
integrality is assumed. In the unramified case a first nonzero residue
coefficient already gives incompatible supports. At ramification index two,
the critical residue forces $s$ to be even and produces a square root of
$3$ by Hensel's lemma. The unique possible lift then has lowest exponent
$-3s/2$, which is again incompatible with $-2s$.

Proposition~\ref{prop:support} supplies a complementary restriction over
any characteristic-zero coefficient field. A polynomial differential
quotient is divisible by the repeated part of the common factor of $x$
and $C$. Its degree bounds the number of distinct common roots, with every
multiplicity retained. Corollary~\ref{cor:noncube} specializes that bound
to a noncube full norm in degrees $(6,10,12)$. Neither statement is used
to enlarge the genus-zero theorem into a general classification.

If these polynomial equations are used in a radical model, entry into the
stated polynomial degree pattern must be proved separately. The original
radical equations, coherent branch relations and their first and second
derivative conditions remain requirements on an actual parametrized model.
The support records those conditions as cleared identities, retaining zero
and shared-root fibers rather than dividing them away. The present exclusion
already contradicts the necessary norm and marked-square system. It does
not assert a separate solution of all the additional radical conditions.

\section{The genus-zero obstruction}

The squarefree part of a nonzero polynomial $A$ means a squarefree
polynomial $a$ in a factorization $A=aS^2$, with its nonzero scalar
retained in $a$ if necessary. For nonsquare $A$, the quadratic normalization
means the smooth projective curve with function field $K(T)(\sqrt A)$;
its genus is its geometric genus. We treat square $A$ separately, since
the corresponding double cover is reducible.

\begin{theorem}\label{thm:main}
Let $K=\mathbb Q(i)$, $s\geq1$, and $x,D,C\in K[T]$ satisfy
\eqref{eq:norm} and
\[
 (\deg x,\deg D,\deg C)=(3s,5s,6s).
\]
Then $A=x^2-D$ is not a square in $K[T]$. Moreover, its quadratic
normalization has positive genus. Equivalently, no triple with these
hypotheses has a genus-zero squarefree quadratic normalization.
\end{theorem}

The proof occupies the next five subsections. No squarefreeness of $x$,
$D$, $C$, or $S$, and no coprimality between them, is assumed. In
particular, the factorization of $A$ below preserves all repeated and
shared factors.

\subsection{Normalization and the quadratic cover}

Write $b=\lc(x)$. The change
\begin{equation}\label{eq:leading-normalization}
 (x,D,C,A,q)\longmapsto
 \left(\frac xb,\frac D{b^2},\frac C{b^3},
       \frac A{b^2},\frac q{b^6}\right)
\end{equation}
is reversible over $K$ and preserves every displayed degree, the square
class of $A$, and the genus of the quadratic normalization. It uses no
root of $b$. We may therefore suppose that $x$ is monic. Since
$\deg D<2\deg x$, the polynomials $A$, $V$ and $f$ in
\eqref{eq:pell} are monic of degrees $6s$, $6s$ and $9s$.

Factor
\[
 A=aS^2
\]
with $a,S$ monic and $a$ squarefree, allowing $a=1$. Put $j=SV$.
Equations \eqref{eq:pell} and \eqref{eq:marked} become
\begin{equation}\label{eq:factored-marking}
 f^2-aj^2=\frac q{16},\qquad
 3Sx^2+aS^3=4j.
\end{equation}
If $a=1$, then $(f-j)(f+j)=q/16$ is a nonzero constant.
Both polynomial factors are constant, so $f$ is constant, contrary to
$\deg f=9s$. This excludes square $A$.

The degree of $a$ is even because $\deg a+2\deg S=6s$.
If it is positive, write $\deg a=2g+2$. Over an algebraic closure,
the double cover $Y^2=a(T)$ has $2g+2$ simple finite branch points;
its two points at infinity are unramified. Riemann--Hurwitz gives
genus $g$. Thus a genus-zero counterexample must have
\begin{equation}\label{eq:g0-degrees}
 \deg a=2,\qquad \deg S=3s-1,\qquad \deg j=9s-1.
\end{equation}
For the rest of the proof assume these equalities.

\subsection{An exact Laurent parametrization}

Write $a(T)=T^2+a_1T+a_0$, and set
\[
 t=T+\frac{a_1}{2},\qquad d=\frac{a_1^2-4a_0}{16}.
\]
Then $a=t^2-4d$, with $d\in K^*$ by squarefreeness. Every
polynomial is now composed with $T=t-a_1/2$. In particular this is an
actual translation of $x,D,C,S,V,f,j$, not merely a change in the
name of the quadratic polynomial.

On $Y^2=t^2-4d$, put $u=(t+Y)/2$. The inverse formulas are
\[
 t=u+\frac d u,\qquad Y=u-\frac d u,
\]
so that
\[
 K[t,Y]/(Y^2-t^2+4d)=K[u,u^{-1}].
\]
The first identity in \eqref{eq:factored-marking} makes $f+jY$
a unit in this Laurent polynomial ring. Every such unit is a scalar
times a monomial: highest and lowest exponents add under multiplication,
and an invertible Laurent polynomial must have exponent width zero.

The highest exponent of $f+jY$ is $9s$, with coefficient $2$.
Indeed, $f$ and $jY$ each contribute $u^{9s}$ with coefficient $1$
by monicity. Consequently the unit and its conjugate are exactly
\begin{equation}\label{eq:laurent-unit}
 f+jY=2u^{9s},\qquad
 f-jY=2d^{9s}u^{-9s},\qquad q=64d^{9s}.
\end{equation}
This fixes both the scalar and the infinity orientation; there is no
remaining unit or sign choice to discard.

For $n\geq0$ define the polynomials $P_n(t,d)$ and $H_n(t,d)$ by
\[
 P_0=2,\quad P_1=t,\qquad H_0=0,\quad H_1=1,
 \qquad R_{n+1}=tR_n-dR_{n-1}.
\]
The recurrence is applied separately to the two sequences. Equivalently,
\[
 P_n=u^n+d^nu^{-n},\qquad
 H_n=\frac{u^n-d^nu^{-n}}{u-d/u}.
\]
It follows from \eqref{eq:laurent-unit} that
\begin{equation}\label{eq:dickson-solution}
 f=P_{9s}(t,d),\qquad j=H_{9s}(t,d).
\end{equation}

Put $m=3s$, choose $\delta$ with $\delta^2=d$, and let
$L=K(\delta)$. In the centered coordinate set $t=\delta Z$ and
make the following changes over $L$:
\begin{align*}
 x_1(Z)&=\delta^{-m}x(\delta Z),&
 S_1(Z)&=\delta^{-(m-1)}S(\delta Z),\\
 V_1(Z)&=\delta^{-2m}V(\delta Z),&
 f_1(Z)&=\delta^{-3m}f(\delta Z),\\
 j_1(Z)&=\delta^{-(3m-1)}j(\delta Z),&
 D_1(Z)&=\delta^{-2m}D(\delta Z).
\end{align*}
One may likewise set $C_1=\delta^{-3m}C(\delta Z)$.
These changes are invertible for either choice of $\delta$.
In the original uncentered coordinate the substitution is
$T=\delta Z-a_1/2$. Homogeneity in the recurrence and
\eqref{eq:factored-marking} give
\begin{align}
 j_1&=H_{3m}(Z,1)=S_1V_1,\label{eq:split-j}\\
 3S_1x_1^2+(Z^2-4)S_1^3&=4H_{3m}(Z,1),\label{eq:split-marking}\\
 D_1&=x_1^2-(Z^2-4)S_1^2,\label{eq:split-D}
\end{align}
with $x_1,S_1$ monic and
\[
 \deg x_1=m,\qquad \deg S_1=m-1,\qquad \deg D_1=5s.
\]
For example, both terms on the left of
\eqref{eq:split-marking} acquire the factor $\delta^{3m-1}$,
the factor used for $j$. None of these changes asserts integrality of
the new coefficients.

Choose any place of $L$ above $3$ and let $F$ be the completion.
The field $\mathbb Q_3(i)$ is unramified over $\mathbb Q_3$, since
$X^2+1$ is irreducible and separable modulo $3$.
As $[L:K]\leq2$, the absolute ramification index $e$ of $F$ is at
most $2$. It suffices to contradict
\eqref{eq:split-j}--\eqref{eq:split-D} over this local field.

\subsection{Support and possible coefficient poles}

Drop the subscripts and rename $Z$ as $T$. In the Laurent ring
$F[z,z^{-1}]$ put
\[
 T=z+z^{-1},\qquad w=z-z^{-1},\qquad
 U=\frac{x+wS}{2},\qquad U^*=U(z^{-1})=\frac{x-wS}{2}.
\]
Here $w^2=T^2-4$. Expanding the cubic difference and using
\eqref{eq:split-marking} gives
\begin{equation}\label{eq:laurent-cubic}
 U^3-(U^*)^3=z^{9s}-z^{-9s},\qquad
 4UU^*=D(T).
\end{equation}
For the first equality, the cubic difference is
$wS(3x^2+w^2S^2)/4=wH_{9s}(T,1)$; the Laurent formula for
$H_{9s}$ gives the claimed right side. Thus it is the entire marked
equation that produces \eqref{eq:laurent-cubic}.

Monicity shows that the highest exponent of $U$ is $m=3s$, with
coefficient $1$, while the coefficients at exponent $-m$ cancel.
Let $\ell$ be its lowest exponent. The highest exponent of $UU^*$
is $m-\ell$: the coefficient there is the nonzero product of the
two extreme coefficients. Since $D(z+z^{-1})$ has highest exponent
$5s$, the second equality in \eqref{eq:laurent-cubic} forces
$\ell=-2s$.

There are no other positive exponents in $U$. Indeed, if $h$ were the
largest positive exponent below $m$ with nonzero coefficient, the highest
nonleading term of $U^3$ would have exponent $2m+h$ and nonzero
coefficient three times the coefficient at $h$. All other correction
terms have smaller exponent. But $(U^*)^3$ has highest exponent
$6s=2m$, and the right side of \eqref{eq:laurent-cubic} has no term
of exponent $2m+h$. This is impossible in characteristic zero. We have
therefore proved the exact support condition
\begin{equation}\label{eq:support}
 U=z^{3s}+R,\qquad
 R=\sum_{j=0}^{2s}c_jz^{-j},\qquad c_{2s}\ne0.
\end{equation}
Up to this point no local coefficient integrality has been used.

Let $v$ be the valuation on $F$, normalized by $v(3)=1$; its value
group is $(1/e)\mathbb Z$. The polynomial $S$ and its monic
quotient $H_{9s}(T,1)/S=V$ have integral coefficients. To justify
this without a reduction assumption, $H_{9s}(T,1)$ is monic and
integral by its recurrence. Its roots are integral over the valuation
ring. The coefficients of each monic factor, as symmetric functions
of subsets of those roots, are integral as well.

Since $wS=U-U^*$, its coefficient at $z^j$ is $-c_j$ for
$1\leq j\leq2s$. These coefficients are integral, so every $c_j$
with $j>0$ is integral. The remaining possible pole is $c_0$.
The marking, divided by $S$, says
\[
 3x^2=4V-(T^2-4)S^2.
\]
Its right side is integral. The Gauss valuation of a product is the sum
of the Gauss valuations, so $v_{\rm G}(x)\geq-1/2$.
Substitution $T=z+z^{-1}$ cannot lower a coefficient valuation;
division by $2$ is by a local unit. Hence $v(c_0)\geq-1/2$.

Compare the coefficient of $z^{6s}$ in
\eqref{eq:laurent-cubic}. On the $U$ side it is $3c_0$;
on the $U^*$ side it is the cube of the highest coefficient
$c_{2s}$. Thus
\begin{equation}\label{eq:middle-coefficient}
 3c_0=c_{2s}^3.
\end{equation}
If $e=1$, the value group and the lower bound already make $c_0$
integral. If $e=2$, its only possible negative valuation is $-1/2$.
In that case \eqref{eq:middle-coefficient} would give
$v(c_{2s})=1/6$, which is outside $(1/2)\mathbb Z$.
Thus every coefficient of $R$ is integral in both cases. This step
includes, and excludes, all coefficient-pole alternatives allowed by
the transformed equation.

Cancel the extreme terms in \eqref{eq:laurent-cubic}. The resulting
identity, used in both local cases, is
\begin{align}\label{eq:expanded-cubic}
 0={}&3\bigl(z^{6s}R-z^{-6s}R^*\bigr)
 +3\bigl(z^{3s}R^2-z^{-3s}(R^*)^2\bigr)
 +R^3-(R^*)^3.
\end{align}

\subsection{The unramified local case}

Suppose $e=1$, and write $\nu$ for the integer valuation with
$\nu(3)=1$. Reducing \eqref{eq:expanded-cubic} modulo the
maximal ideal gives $(\overline R-\overline {R^*})^3=0$.
The residue Laurent ring is a domain, so Frobenius is injective there.
The negative and positive nonconstant supports are disjoint; it follows
that $\nu(c_j)\geq1$ for every $j>0$.
Equation \eqref{eq:middle-coefficient} then gives
$\nu(c_0)\geq2$. In particular $R\ne0$ is divisible by $3$.

Let $k\geq1$ be its minimum coefficient valuation, and put
$r=\overline{R/3^k}\ne0$. Divide \eqref{eq:expanded-cubic}
by $3^{k+1}$ and reduce. The quadratic terms retain valuation at
least $k>0$ and the cubic terms at least $2k-1>0$. Consequently
\begin{equation}\label{eq:disjoint-support}
 z^{6s}r-z^{-6s}r^*=0.
\end{equation}
The first term has support in $[4s,6s]$ and the second in
$[-6s,-4s]$. These intervals are disjoint, so their nonzero terms
cannot cancel. This excludes $e=1$.

\subsection{Ramification index two and the critical residue}

Suppose $e=2$. Choose a uniformizer $\pi$ and integer valuation
$\nu$ such that $\nu(\pi)=1$ and $\nu(3)=2$. Put
$\gamma=\pi^2/3$, a unit. The same residue argument gives
$\nu(c_j)\geq1$ for $j>0$, and
\eqref{eq:middle-coefficient} gives $\nu(c_0)\geq1$.

Let $k$ be the minimum coefficient valuation of $R$. If $k\geq2$,
divide \eqref{eq:expanded-cubic} by $3\pi^k$ and reduce.
The quadratic and cubic terms retain valuation at least $k$ and
$2k-2$, respectively, both positive. Equation
\eqref{eq:disjoint-support} follows once more and is impossible.
It remains to treat exactly the critical case $k=1$.

Over the residue field define the nonzero polynomial
\[
 b(z)=\sum_{j=0}^{2s}\overline{c_j/\pi}\,z^j.
\]
Divide \eqref{eq:expanded-cubic} by $3\pi$ and take its
positive-exponent part after reduction. The quadratic terms vanish,
and characteristic $3$ gives
\begin{equation}\label{eq:critical-digit}
 z^{6s}b(z^{-1})=\overline\gamma\bigl(b(z)^3-b(0)^3\bigr).
\end{equation}
The subtraction of the constant cube is necessary: only the strictly
positive exponents of $b(z)^3$ occur on this side.

Let $J\subseteq\{0,\ldots,2s\}$ be the nonempty exponent support
of $b$. Both sides of \eqref{eq:critical-digit} have injectively
parametrized supports, so
\[
 6s-J=3\bigl(J\setminus\{0\}\bigr).
\]
Equality of cardinalities first excludes $0$ from $J$. Put
$r=\min J$ and $t=\max J$. Comparing extreme exponents yields
\[
 6s-t=3r,\qquad 6s-r=3t.
\]
Subtracting gives $r=t$, and then $r=t=3s/2$. Thus $s$ must be
even, $b$ has one term, and its coefficient $b_{3s/2}$ satisfies
\[
 \overline\gamma\,b_{3s/2}^{\,2}=1.
\]
If $s$ is odd we already have a contradiction.

For even $s$, apply Hensel's lemma to $X^2-\gamma^{-1}$ with
initial residue $b_{3s/2}$. Its derivative is a unit because the
residue characteristic is $3$ and this residue is nonzero. There
is therefore a unit $h\in F$ with
$h^2=\gamma^{-1}$ and $\overline h=b_{3s/2}$. Define
\[
 \lambda=\pi h.
\]
Then
\begin{equation}\label{eq:hensel-root}
 \lambda^2=3,\qquad
 c_{3s/2}\equiv\lambda\pmod{\pi^2},\qquad
 c_j\equiv0\pmod{\pi^2}\quad(j\ne3s/2).
\end{equation}
The needed square root of $3$ has been deduced in the completion;
it has not been assumed to lie in the global coefficient field.

Consider the comparison Laurent polynomial
\begin{equation}\label{eq:comparison}
 U_0=z^{3s}+\lambda z^{-3s/2}.
\end{equation}
It satisfies the cubic difference in
\eqref{eq:laurent-cubic}. Indeed, writing $n=3s/2$, the mixed
terms in $(z^{2n}+\lambda z^{-n})^3$ have coefficients
$3\lambda$ and $3\lambda^2$, and cancel those in its reciprocal
difference because $\lambda^3=3\lambda$ and
$\lambda^2=3$; the surviving terms are $z^{6n}-z^{-6n}$.
This is a comparison for the local equation, not an asserted source
with the prescribed degree pattern.

We show that it is the only possible lift of the critical residue.
Put $\Delta=U-U_0$. By \eqref{eq:hensel-root}, its coefficients
are divisible by $\pi^2$, and its support lies in $[-2s,0]$.
If $\Delta\ne0$, let $k\geq2$ be its minimum coefficient
valuation, and let $a=\overline{\Delta/\pi^k}\ne0$.
Subtract the cubic equations for $U$ and $U_0$ to get
\begin{align*}
 0={}&3\bigl(U_0^2\Delta-(U_0^*)^2\Delta^*\bigr)\\
 &+3\bigl(U_0\Delta^2-U_0^*(\Delta^*)^2\bigr)
   +\Delta^3-(\Delta^*)^3.
\end{align*}
Divide by $3\pi^k$ and reduce. The last two groups retain
valuations at least $k$ and $2k-2$. Since
$\overline{U_0}=z^{3s}$, the surviving equality is
\[
 z^{6s}a-z^{-6s}a^*=0.
\]
The disjoint intervals used in \eqref{eq:disjoint-support} again
make this impossible. Hence $U=U_0$ exactly.

But the lowest exponent of $U_0$ is $-3s/2$, strictly greater
than $-2s$, contradicting \eqref{eq:support}.
This excludes $e=2$ and completes the proof of
Theorem~\ref{thm:main}.
\hfill$\square$

Every change leading to this contradiction was reversible in its stated
field: leading-coefficient scaling, actual translation, factorization with
all square multiplicities, and a coefficient extension of degree at most
two. The obstruction is therefore uniform in $s$ and in the original
coefficients. It uses no finite census or classification of torsion or
cyclotomic twists.

\section{A bound for common-factor support}

We now give a separate necessary condition with no genus hypothesis.
For a nonzero polynomial $G$, let $\rad(G)$ be the monic product of
its distinct monic irreducible factors. Its degree counts distinct
geometric roots in characteristic zero.

\begin{proposition}\label{prop:support}
Let $k$ be a field of characteristic zero and let $x,D,C\in k[T]$
satisfy
\[
 q=C^2-8Cx^3+6CxD+D^3\in k^*,
\]
with
\[
 m=\deg x>0,\qquad m<d=\deg D<2m,\qquad \deg C<3m.
\]
Put $G=\gcd(x,C)$, chosen monic, $k_0=\deg G$, and
$\rho=\deg\rad(G)$, with $G=\rad(G)=1$ if $k_0=0$.
Then
\begin{equation}\label{eq:common-support-bound}
 \rho\geq 2m+2k_0-2d+1.
\end{equation}
\end{proposition}

\begin{proof}
First $C\ne0$, since otherwise $D^3=q$ would be constant.
Write $c=\deg C$. Among the terms involving $C$, the degree
$c+3m$ of $-8Cx^3$ is strictly greater than the degrees of
$C^2$ and $6CxD$. The top degree must therefore tie that of
$D^3$, giving
\begin{equation}\label{eq:C-degree}
 c=3d-3m>0.
\end{equation}

Set $A=x^2-D$, $B=4x^2-D$ and $E=C-4x^3+3xD$.
Expansion of the original norm gives
\[
 E^2-AB^2=q.
\]
In particular $\gcd(E,B)=1$. Differentiating gives
$B\mid2EE'$, and hence $B\mid E'$.
Consequently both
\[
 H=\frac{E'}B+3x'=\frac{C'+3xD'}B
 \quad\hbox{and}\quad
 L=4xH-3D'=\frac{4xC'+3DD'}B
\]
are polynomials. As $\deg B=2m$ and, by \eqref{eq:C-degree},
\[
 \deg(4xC')=3d-2m-1<2d-1=\deg(3DD'),
\]
the polynomial $L$ is nonzero and has exact degree
\begin{equation}\label{eq:L-degree}
 \deg L=2d-2m-1.
\end{equation}

Let $P$ be any monic irreducible factor of $G$, and put
$a=\ord_Px$, $b=\ord_PC$, and $g=\min(a,b)$.
The original norm implies
\[
 P^{2g}\mid D^3-q.
\]
The polynomial $D$ is a unit at $P$, since $q\ne0$.
Differentiation therefore gives
$\ord_PD'\geq2g-1$. Also
$\ord_P(xC')\geq a+b-1\geq2g-1$.
Since $B\equiv-D\pmod P$, the denominator in the displayed
quotient for $L$ is a unit at $P$. Thus
$\ord_PL\geq2g-1$.

Multiplying this divisibility over the distinct factors of $G$ yields
\[
 \frac{G^2}{\rad(G)}\mid L.
\]
Taking degrees in this exact divisibility and using
\eqref{eq:L-degree} proves
$2k_0-\rho\leq2d-2m-1$, as required.
\end{proof}

The argument retains each multiplicity $g=\min(a,b)$ separately.
It does not assume that either $x$ or $C$ is squarefree, and it
does not specialize a root or invert a leading coefficient to remove
an exceptional case. The bound can be vacuous for a small common factor;
it supplies no existence assertion in that situation.

\begin{corollary}\label{cor:noncube}
Under the hypotheses of Proposition~\ref{prop:support}, suppose in
addition that $q$ is not a cube in $k$ and
\[
 (\deg x,\deg D,\deg C)=(6,10,12).
\]
Then $G=\gcd(x,C)$ is squarefree, and its complete possibilities
as a common factor are:
\[
 1;\qquad\text{one irreducible cubic};\qquad
 \text{one irreducible sextic};\qquad
 \text{two distinct irreducible cubics}.
\]
In the last case their product is understood. In particular a repeated
irreducible cubic cannot divide both $x$ and $C$ with multiplicity two.
\end{corollary}

\begin{proof}
For any irreducible factor $P$ of $G$, take a root $\alpha$ in
an algebraic closure. Substituting $x(\alpha)=C(\alpha)=0$ in
the entire original norm gives $D(\alpha)^3=q$.
The polynomial $X^3-q$ is irreducible over $k$, since a reducible
cubic has a root and $q$ is not a cube. Thus the degree-three
extension $k(D(\alpha))/k$ is contained in $k(\alpha)/k$.
The tower law shows that $\deg P$ is divisible by $3$.
Consequently $k_0$ and $\rho$ are both multiples of $3$.

Since $k_0\leq6$, the possible common-factor degrees are
$0,3,6$. At degree $3$ the factor is an irreducible cubic and
is squarefree. At degree $6$, Proposition~\ref{prop:support}
gives
\[
 \rho\geq2\cdot6+2\cdot6-2\cdot10+1=5.
\]
The only multiple of $3$ between $5$ and $6$ is $6$.
Thus $G$ is squarefree here as well, and its irreducible factor
degrees give exactly the listed alternatives.
\end{proof}

The hypothesis concerns the full constant $q$ of
Proposition~\ref{prop:support}. It is not a condition on an auxiliary norm.
The conclusion concerns only the actual common factor: a repeated
root of $x$ can remain if $C$ has smaller multiplicity there, and
roots not shared with $C$ are unrestricted by this corollary.
The squarefree alternatives are necessary possibilities, not a
classification of existing triples.

\section{Relation to polynomial Pell equations}\label{sec:related}

Polynomial Pell solutions and their generation by powers of a minimal
solution are classical. Dubickas and Steuding~\cite{DS} give an elementary
algebraic account, including the quadratic-radicand case and a root-count
obstruction. The Laurent-unit reduction used above is an instance of that
standard structure. The genus-zero condition alone does not obstruct a Pell
solution: a squarefree quadratic radicand has two distinct roots and admits
the familiar Dickson or Chebyshev solutions. The additional square condition
\eqref{eq:marked}, together with the exact degree of $D$, is essential here.

The singular genus-zero setting, in which a squarefree quadratic is
multiplied by a square conductor, is treated by Ballini and
Veneziano~\cite{BV}. Their Section~3 and Remark~3.4 describe Pellianity
through a Chebyshev-divisor condition. In our proof the conductor already
divides the relevant Dickson polynomial. The extra marked-square condition
is what the local proof of Theorem~\ref{thm:main} treats. Barroero,
Capuano and Zannier~\cite{BCZ} study Pell powers and their associated
almost-Belyi maps. We use neither a new classification of Pell powers nor
a new general ramification theorem.

Laurent decomposition theory also gives important structural background.
Zieve~\cite{Zieve} classifies equalities of functional compositions of
Laurent polynomials. Equation~\eqref{eq:laurent-cubic} is an additive
difference of reciprocal cubes. No functional-composition classification
is used in its local proof. These comparisons identify the standard tools;
they do not assert independence from every possible consequence of the
literature.

There is a separate Gaussian-cubic comparison worth making explicit.
Rajput~\cite[Theorem~8.5]{Rajput} considers
\[
 \mathcal W(u,v,w)=\overline u\,vw+u\,\overline v\,w+uv\,\overline w
\]
for rational functions in a real variable with coefficients in $\K$,
where the bar conjugates coefficients. His degree formula rules out
nonconstant polynomial families with nonzero constant $\mathcal W$.
The involution in our quadratic Pell field fixes $\K$, including $i$,
and becomes inversion of the Laurent parameter. It exchanges the two
ends rather than preserving the degree at one end. A $\K$-preserving
change of coordinate cannot identify it with coefficient conjugation,
which sends $i$ to $-i$. Thus rationality of the genus-zero curve does
not supply the hypotheses of that theorem. We make no claim about the
classification or the balanced-unit-triple problem in~\cite{Rajput}.

The norm and marked-square dictionary also occurs in the constrained
degree-$(5,8,9)$ classification of~\cite{barritzD5}. Its use here is
background. Theorem~\ref{thm:main} addresses the different degree ratios
$(3s,5s,6s)$ at every positive scale, with a local pole and critical-digit
argument. No classification of all higher-degree sources is inferred.

\section{Scope, further extensions, and assurance}\label{sec:assurance}

\subsection*{Scope and further directions}
The principal theorem concerns polynomial coefficients over $\K$, a
nonzero constant norm, the exact degree pattern stated in the theorem,
and the genus of the squarefree quadratic normalization. Repeated and
shared roots are retained. Coefficient denominators introduced by the
quadratic scalar extension are allowed in the local proof. Rational
sources with parameter poles, zero norm, other degree patterns and
genus-one or higher normalizations are separate domains. No claim is
made that every arithmetic radical tuple admits such a polynomial
source, or that an arbitrary construction has a monic sextic selector.
The unrestricted radical-approximation exponent is not determined here.

The multiplicity bound has its own characteristic-zero degree hypotheses.
Its noncube corollary concerns the full constant norm and the actual
common factor; it does not make $x$ and $C$ separately squarefree.
Understanding higher-genus sources or extending the local theorem to
coefficient fields of greater ramification would require further work.

\subsection*{Research standard, status and verification}
This preparation follows AIM-R v2.6 Accepted~\cite{aimr}. The principal
statements retain \emph{candidate} status, supported by the written
general proofs and recorded adversarial AI review of their underlying
components. The decisive all-scale argument is the local proof printed
here, not an extrapolation of finite computations. Its standard inputs
are the genus formula for a squarefree double cover, Laurent units,
elementary local-field valuations and Hensel lifting. The accompanying
Public Research Assurance Record and Verification and Reproducibility
Report distinguish component proof review, this edition's exposition
checks, finite identity diagnostics and file integrity. No formal proof
or qualified-human verification is credited.

\subsection*{AI assistance and actual human assessment}
OpenAI GPT and Codex systems assisted with derivation, proof development,
literature comparison, programming and exposition. Claude (Anthropic)
examined the shared norm--Pell and marked-square identities in the cited
degree-five work; GPT systems supplied adversarial AI review of the principal
theorem components. The support records these distinct scopes.
Robert Barritz selected the target and scope, commissioned the work and
reviews, and retains responsibility for presentation, release decisions
and corrections. These leadership actions are distinct from mathematical
verification. The retained records do not establish qualified human
examination of the complete argument; none is credited.

\subsection*{Tools and computational resources}
The mathematical argument can be read without a computer algebra system,
solver, accelerator, network connection or external AI service. Any
accompanying finite diagnostic checks use exact arithmetic and test
displayed identities; they do not verify the universal local-field
argument. Python and \LaTeX{} were used for support preparation and
artifact checks. Commands, dependencies, executed scopes and resource
records belong to the subordinate report. AI-service inference costs
were not measured.

\subsection*{Reproducibility and supporting material}
The matching archive is
\begin{center}
{\small\nolinkurl{GRS_Global_GenusZero_Support_v1_r3_20261027.zip}}
\end{center}
Its \nolinkurl{README.md} separates reading the written proof, checking
file identities and running the available exact diagnostics.
The \nolinkurl{PROOF_MAP.json}, \nolinkurl{STATEMENTS_ONLY.md},
\nolinkurl{SOURCE_GATE_MATRIX.md} and
\nolinkurl{VERIFICATION_AND_REPRODUCIBILITY_REPORT.md}
identify the statements, premises, exceptional domains and actual
verification coverage. Article source and the matching PDF are included;
the edition manifest records their exact identities. A file hash is an
identity check, not mathematical verification.

\subsection*{Reuse and declarations}
Original article text and supporting material follow the author's
CC0~1.0 Universal policy. Cited third-party works retain their own
rights; the support distinguishes those materials from original files.

\subsection*{Corrections}
Robert Barritz is responsible for acting on material reports. Reports
should identify the edition and affected statement through
\url{https://tally.so/r/XxVr7O}. This address is printed for use with
a downloaded copy. The AIM-R correction process preserves released
editions and links substantive corrections, with its normal
acknowledgement and interim-status deadlines. A credible report that a
load-bearing argument cannot be followed also requires examination.

\end{document}